\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[margin=27mm,top=24mm,bottom=27mm]{geometry}
\definecolor{ink}{HTML}{172F43}
\definecolor{sea}{HTML}{147D83}
\definecolor{sand}{HTML}{D69438}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\archive}{\href{https://github.com/wjinhui/packing37/releases/download/v1/packing37-v1.zip}{\texttt{packing37-v1.zip}} (SHA-256 prefix \texttt{1231ab7d2f0180f3})}
\title{The Optimal Packing of 37 Equal Disks in a Circle}
\author{GPT-6.3 Astra \and GPT-6.2 Sol \and Jinhui Wang\thanks{Corresponding author: \href{mailto:wangjinhui@whu.edu.cn}{\texttt{wangjinhui@whu.edu.cn}}.}}
\hypersetup{pdfauthor={GPT-6.3 Astra, GPT-6.2 Sol, Jinhui Wang}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The smallest disk containing 37 closed unit disks with pairwise disjoint
interiors has radius $1+\csc(\pi/18)$. This proves the optimality of the
curved hexagonal packing exhibited by Lubachevsky and Graham. More precisely,
put $B=1/(2\sin(\pi/18))$. Among any 37 points of mutual distances at least
one in $|z|\le B$, exactly 18 lie in $B-1/B\le |z|\le B$. We replace the
outer points by a single bound on the sum of radial charges of the remaining
points. Inserting intervals proportional to these charges into the angular
order gives a finite search in which one vector retains separation bounds
from an entire prefix. The proof is formalized in Lean, with the finite
checks evaluated using native compilation.
\end{abstract}

\section{The result and the configuration}

A hexagonal patch of the triangular lattice consists of a central point
and $k$ rings of $6,12,\ldots,6k$ points, or $3k(k+1)+1$ points in all.
For $k=3$ the six spokes can be bent so that the 18 outer centers form a
regular polygon. Lubachevsky and Graham exhibited this 37-disk packing in
1995~\cite[Fig.~2.1]{LG95}. Their curved hexagonal construction has ratio
of container diameter to disk diameter $1+\csc(\pi/(6k))$
\cite[Fig.~2.1 and Eq.~(3)]{LG}. For $k=2$ (19 disks), optimality was
proved by Fodor~\cite{Fodor}. For $k=3$ the configuration was reported as
the best found by search; see also~\cite[Fig.~5]{GLNO}. We give a matching
lower bound over arbitrary packings.

\begin{theorem}\label{thm:main}
A closed disk of radius $R$ contains 37 closed unit disks with pairwise
disjoint interiors if and only if
\[
 R\ge 1+\csc(\pi/18)=6.7587704831\ldots .
\]
\end{theorem}

Halve all lengths. The centers now have mutual distances at least one and
must have modulus at most $(R-1)/2$. Write
\[
 B=\frac1{2\sin 10^\circ}=1+2\cos20^\circ,\qquad C=B-1/B.
\]
The identity follows from the triple-angle formula for $\sin 10^\circ$.
We prove the following more precise statement about the centers.

\begin{theorem}[Shell count]\label{thm:shell}
Among any 37 points of mutual distances at least one in $|z|\le B$,
exactly 18 satisfy $C\le |z|\le B$.
\end{theorem}

The easy direction is that at most 18 points lie in the shell: they can be
pushed radially to $|z|=B$, where each needs $20^\circ$. The difficulty is
to rule out trading one or more shell points for extra points inside. We
will allow the inner points to use the angular space released by the missing
shell points in any proportions, regardless of where that space occurs.
Even this relaxation is infeasible.

\paragraph{Proof strategy.} Consider the first trade: 17 shell points leave
20 inside, with just one shell point's worth of angular space to share.
We price this allowance in degrees and insert the resulting intervals into
the angular order. A search for low average spacing forces a point near
the origin and leaves only two possible counts after its removal. We then
ask a more restrictive question: starting at a specified point, can we
return to it in exactly the prescribed number of steps? Neither search
assumes a contact graph or rotational symmetry.

\subsection*{Attainment}
\noindent\begin{minipage}[c]{.46\linewidth}
\centering\begin{tikzpicture}[scale=0.99,draw=ink,line width=.38pt]
  \pgfmathsetmacro{\wall}{1+2*cos(20)}
  \draw[line width=.75pt] (0,0) circle[radius={\wall+0.5}];
  \foreach \j in {0,...,17} {
    \draw[fill=sea!22] (20*\j:\wall) circle[radius=.5];
  }
  \foreach \j in {0,...,5} {
    \draw[fill=sand!21] (60*\j:1) circle[radius=.5];
    \draw[fill=sand!21] (60*\j+10:{2*cos(10)}) circle[radius=.5];
    \draw[fill=sand!21] (60*\j+40:{2*cos(20)}) circle[radius=.5];
  }
  \draw[fill=sand!21] (0,0) circle[radius=.5];
  \foreach \pos/\lab in {{0:0}/O,{0:1}/A,{10:{2*cos(10)}}/D,
                           {40:{2*cos(20)}}/E,{20:\wall}/{Bq}} {
    \fill[ink] (\pos) circle[radius=1pt];
    \node[below=1pt,inner sep=1pt,font=\small,text=ink] at (\pos) {$\lab$};
  }
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{.51\linewidth}
Let $q=e^{i\pi/9}$ and $w=q^3$. Take the origin $O$, the 18 points $Bq^j$
for $0\le j<18$, and the six rotations by powers of $w$ of each of
\[
 A=1,\qquad D=1+q,\qquad E=w+q.
\]
The polar coordinates of these three representatives are
\[
\begin{array}{c@{\qquad}cc}
 & \text{radius} & \text{angle}\\\midrule
 A & 1 & 0^\circ\\
 D & 2\cos10^\circ & 10^\circ\\
 E & 2\cos20^\circ & 40^\circ .
\end{array}
\]
The drawing shows disks of radius $1/2$; the outer 18 are shaded blue.
\end{minipage}

\medskip
Within each orbit the shortest chord has length at least one. For two
orbits it suffices to check the smallest angular difference. Among the three
inner orbits these differences are attained by $(A,D)$, $(wA,E)$ and
$(D,E)$, all at distance one. The outer orbit is more than one unit from
the orbit of $A$ by radius alone. For $D$ use $Bq-D=q^2$, and for $E$ use
$B-|E|=1$. This proves attainment.

\section{Eliminating the shell points}\label{sec:budget}

We adapt the radial projection, corner test and disjoint angular intervals
of nor~\cite[Lemmas 2.1--2.3 and 2.6]{nor} for 15--18 and 20 disks. We do
not use any smaller packing theorem.

\begin{lemma}\label{lem:push}
Moving a point $ru$, $|u|=1$, $C\le r\le B$, to $Bu$ does not decrease
its distance to any other point $y$ of the packing. The distance strictly
increases if $r<B$ and $|y|<B$.
\end{lemma}
\begin{proof}
Since $|ru-y|^2\ge1$, we have
\[
 |Bu-y|^2-|ru-y|^2=(B-r)(B+r-2u\cdot y)
 \ge \frac{B-r}{r}(Br-|y|^2+1).
\]
Use $Br\ge BC=B^2-1$.
\end{proof}

Apply the lemma successively. The projected shell points have angular
separations at least $20^\circ$, so their number $m$ is at most 18. If all
points originally had modulus strictly less than $B$, the first move of each
pair of shell points would strictly increase their distance, giving $m<18$.
Thus Theorem~\ref{thm:shell} implies the lower bound in Theorem~\ref{thm:main}.
At equality the projected shell is a regular 18-gon.

For positive radii $r,s$, let $g(r,s)$ be the minimum angular separation
needed for distance one or more. Angles and time intervals below are in
degrees, with the degree sign sometimes omitted. Set
\[
 g(r,s)=\begin{cases}
 360 & r+s<1,\\
 0 & |r-s|\ge1,\\
 \arccos\big((r^2+s^2-1)/(2rs)\big)&\text{otherwise}.
 \end{cases}
\]
The first case is impossible for distinct points; the value 360 also works
for two visits to the same point one turn apart. For a fixed angle $\theta$,
$r^2+s^2-2rs\cos\theta$ is separately convex in $r,s$. Thus the minimum of
$g$ at the four corners of a rectangle of radii is a lower bound throughout:
if a pair is feasible at an angle, some corner is feasible at that angle.

Put
\[
 b=2.879390>B,\qquad c=2.532100>b-1/b>C,\qquad s_0=1.969620.
\]
The first two constants round the outer and inner shell radii upwards.
The third is just above $2\cos10^\circ$: in the construction, $D$ fits
halfway between neighboring shell directions. A shell point already
occupies 10 degrees on each side. We charge an inner point only for the
extra half-width it requires beyond those 10 degrees, capped at 10.
\begin{center}\begin{tikzpicture}[x=.19cm,y=1cm,font=\small,text=ink,draw=ink]
\draw[->] (-13,0)--(34,0);
\foreach \x/\w/\col/\lab in {0/10/sea/shell,16/6/sand/inner}{
  \filldraw[fill=\col!23,draw=\col] (\x-\w,-.11) rectangle (\x+\w,.11);
  \fill[ink] (\x,0) circle(1.3pt) node[above=5pt]{\lab};
}
\draw[<->,>=stealth] (0,-.36)--node[below]{$10^\circ$}(10,-.36);
\draw[<->,>=stealth] (10,-.36)--node[below]{$10f$}(16,-.36);
\node[anchor=west,align=left] at (38,0) {directions\\(schematic)};
\end{tikzpicture}\end{center}
Define the radial charge for $0\le r\le c$ by
\[
 f(r)=\begin{cases}
 0 & r<s_0,\\
 \min\{1,\max\{0,g(b,r)/10-1\}\} & r\ge s_0 .
 \end{cases}
\]
It is nondecreasing: on $[s_0,c]$ the cosine in the expression for $g(b,r)$
decreases since $r^2<b^2-1$. The rational comparisons here and the numerical
gap bounds below can be checked by Appendix~\ref{app:data}.

\begin{lemma}[Angular budget]\label{lem:budget}
If $m\le17$, the $K=37-m\ge20$ remaining points have radii satisfying
\begin{equation}\label{eq:budget}
 0\le r_i\le c,\qquad \sum_{i=1}^K f(r_i)\le K-19.
\end{equation}
\end{lemma}
\begin{proof}
On the circle of directions put an arc of half-width 10 at each projected
shell point and an arc of half-width $10 f(r_i)$ at each remaining point
with positive charge. These arcs have disjoint interiors. Indeed, moving
a shell point out from $B$ to $b$ only increases its distance to an inner
point: the derivative of the squared distance at radius $t\ge B$ is
$2(t-r_i\cos\theta)>0$. Thus a mixed pair with $f(r_i)>0$ has angular
separation at least $g(b,r_i)\ge10+10f(r_i)$. Two charged radii lie in
$[s_0,c]$, where the four-corner test gives a gap of at least 20. Hence
$20m+20\sum_i f(r_i)\le360$.
\end{proof}

For example, with 17 shell points the remaining 20 points together can
spend only one unit of charge. From now on we discard the shell entirely.

\section{An angular order with inserted intervals}\label{sec:order}

There are now two budgets: 360 degrees and $K-19$ units of charge.
At a price of $P$ degrees per unit, a full turn including charges can
cost at most $360+P(K-19)$. It suffices to find one price for which every
order costs more. We allow an additional fixed fee in two cases where
at most one point can incur it.

Consider $N$ unit-separated points of positive radius, with nonnegative
fees $q_i$. We use $q_i=P f(r_i)+J\,\mathbf 1_{r_i\le0.30}$, where $J=0$
except in two periodic searches. Increasing $P$ makes the separation bounds stronger for points
of large radius, but also increases the available time per turn. We are
free to choose a different $P$ in each case.

Sort by angle, breaking ties arbitrarily. At angle $\theta_i$ insert an
interval of length $q_i$ and mark its midpoint. In the resulting time
coordinate the marks and period are
\[
 t_i=\theta_i+\sum_{h<i}q_h+q_i/2,\qquad T=360+\sum_i q_i.
\]
\begin{center}\begin{tikzpicture}[x=.96cm,y=.82cm,draw=ink,text=ink,font=\small,>=stealth]
  \draw[->] (-.25,0) -- (10.55,0) node[right] {angle};
  \draw[->] (-.25,-1.6) -- (10.55,-1.6) node[right] {time};
  \foreach \x/\l/\r/\a in {0/0/1/i,3/4/5.6/h,6.2/8.8/10/j} {
    \draw[sea!70,densely dotted] (\x,0) -- (\l,-1.6) (\x,0) -- (\r,-1.6);
    \fill[sea!25] (\l,-1.76) rectangle (\r,-1.44);
    \draw[sea,line width=.6pt] (\l,-1.44) -- (\l,-1.76) -- (\r,-1.76) -- (\r,-1.44) -- cycle;
    \fill[ink] (\x,0) circle[radius=1.25pt] node[above] {$\theta_{\a}$};
    \fill[ink] ({(\l+\r)/2},-1.6) circle[radius=1.25pt] node[below=3pt] {$t_{\a}$};
    \node[above=4pt] at ({(\l+\r)/2},-1.6) {$q_{\a}$};
  }
\end{tikzpicture}\end{center}
The interval between two marks contains half of each endpoint fee and all
the intermediate fees. In particular, extending periodically by
$t_{i+N}=t_i+T$, for \emph{every} $i<j$ we have
\begin{equation}\label{eq:marks}
 t_j-t_i\ge g(r_i,r_j)+(q_i+q_j)/2+\sum_{i<h<j}q_h.
\end{equation}
This includes crossings of the initial cut and returns to the same point,
since in the latter case the angular advance is at least 360.

\subsection{A vector of bounds for future marks}

Why keep more than the last mark? For radii $1,2,1$ both adjacent
angular gaps can individually vanish, but the two unit radii require
at least $60^\circ$ between them. We keep the earliest possible time
bound for each type of future point, rather than the list of past points.

Cover the allowed radii by finitely many closed intervals, called letters.
Assign each point a covering letter $a_i$, keeping its real radius. For each
letter and pair of letters precompute lower bounds
\begin{equation}\label{eq:edges}
 p_{a_i}\le q_i,\qquad G_{a_i a_j}\le g(r_i,r_j)+(q_i+q_j)/2.
\end{equation}
A letter may occur arbitrarily often. Translate the times to make $t_0=0$.
After processing the first $d$ letters, keep a vector $v$ with the property
\begin{equation}\label{eq:invariant}
 t_i\ge v_{a_i}+\sum_{d\le h<i}q_h\qquad (i\ge d).
\end{equation}
For $d=1$ take $v_a=G_{a_0 a}$. If the next letter is $j=a_d$, use
\begin{equation}\label{eq:step}
 v'_a=\max\{v_a+p_j,\ v_j+G_{ja}\}.
\end{equation}
Indeed, the old bound for each $i>d$ includes $q_d\ge p_j$, giving the first
term. For the second, use $t_d\ge v_j$ and apply~\eqref{eq:marks} to $d,i$.
Both terms leave the same sum of future fees in~\eqref{eq:invariant}.
For example, after just two letters $b,j$, the bound for a third letter $a$
is $\max\{G_{ba}+p_j,G_{bj}+G_{ja}\}$. The first term matters when the
first and third radii are close but the middle radius is far from both:
the two adjacent angular gaps may vanish while the nonadjacent one cannot.

The \emph{frontier} is the list of vectors for the prefixes still under
consideration. For each possible next letter, form successors and discard
any vector $w$ for which another retained vector satisfies $v\le w$
coordinatewise. Substitution of $v$ for $w$ preserves~\eqref{eq:invariant}
and the update is monotone. Hence every realizable prefix remains covered
by some retained vector, which need not itself come from a realizable prefix.

\subsection{Excluding a period by a finite prefix}

\begin{lemma}\label{lem:prefix}
If $T\le NL$, the marks can be cyclically relabeled and translated so that
$t_0=0$ and $t_i\le iL$ for all $i\ge0$.
\end{lemma}
\begin{proof}
Start at a maximum of $t_j-jL$ over one period. Going forward a whole
period adds $T-NL\le0$ to this expression.
\end{proof}

Store $v_a-dL$ instead of $v_a$ after $d$ marks. Initialize with all rows
$G_{j,*}-L$, allow a next letter $j$ only if its stored coordinate is
nonpositive, and subtract $L$ from every output of~\eqref{eq:step} applied
to the stored row. A smaller row allows every choice allowed by a larger
one. By the lemma, emptiness at \emph{any} finite depth rules out such a
period, even if the depth exceeds the number of points.

\section{Reducing to two counts}\label{sec:counts}

Suppose $K\ge20$ unit-separated points satisfy~\eqref{eq:budget}. The first
three rows of Table~\ref{tab:prefix} use $N=K$. The first covers a minimum
radius at least $0.30$. If the minimum is in $[l,h]\subset[0.15,0.30]$,
every other radius is at least $1-h$ by the triangle inequality. In rows 2
and 3 the unique small point pays an extra $J=10$. In each row
\[
 T\le360+P(K-19)+J\le KL:
\]
it suffices to check $K=20$, since $L>P$.

\begin{table}[ht]
\centering\small
\caption{Periodic searches. Length counts the initial mark. The last row is
used after removing the point of smallest radius.}\label{tab:prefix}
\begin{tabular}{clrrrrr}
\toprule
$N$ & Allowed radii & $P$ & $J$ & $L$ & Letters & Empty at length\\
\midrule
$\ge20$ & $[0.30,c]$ & 18.8 & 0 & 18.94 & 63 & 40\\
$\ge20$ & $[0.20,0.30]\cup[0.70,c]$ & 17.8 & 10 & 19.39 & 54 & 69\\
$\ge20$ & $[0.15,0.20]\cup[0.80,c]$ & 17.8 & 10 & 19.39 & 54 & 103\\
$\ge21$ & $[0.85,c]$ & 16.95 & 0 & 19.57 & 73 & 117\\
\bottomrule
\end{tabular}
\end{table}

The first three empty frontiers force a point of radius less than $0.15$.
Remove it, whether or not it is the origin. The remaining $k=K-1\ge19$
points satisfy
\begin{equation}\label{eq:remaining}
 0.85<r_i\le c,\qquad \sum_i f(r_i)\le k-18.
\end{equation}
If $k\ge21$, then $360+16.95(k-18)\le19.57k$ and the last row gives a
contradiction. Thus $k=19$ or $20$.

\begin{lemma}\label{lem:anchor}
The least radius $x$ strictly above $1.152$ exists and is less than $1.8$.
\end{lemma}
\begin{proof}
In $[0.85,1.152]$ the four-corner test gives a gap of at least $51.429$;
since $7\cdot51.429>360$, at most six points lie there. If $x\ge1.8$, take
$h=k-6\ge13$ points in $[1.8,c]$. Throughout this annulus the weighted edge
calculation of Appendix~\ref{app:data} gives
\[
 g(r,s)+22.3\,(f(r)+f(s))/2\ge29.409.
\]
Sum over cyclically consecutive pairs of the chosen points. Each fee occurs
once, so by~\eqref{eq:remaining}
\[
 29.409h\le360+22.3(k-18)=360+22.3(h-12).
\]
But $13\cdot29.409=382.317>382.3$ and $29.409>22.3$.
\end{proof}

\section{Returning to an anchor}\label{sec:seam}

The counts $k=19,20$ correspond to 17 and 16 shell points respectively.
We no longer test just an average: the order must close after exactly
$k$ steps. The choice of the least radius above $1.152$ also excludes
all radii strictly between $1.152$ and $x$.

Cut the circular order at a point of radius $x$ from Lemma~\ref{lem:anchor},
the \emph{anchor}. If $x\in[l,h]$, the other points need only the ordinary
letters covering $[0.85,1.152]\cup[l,c]$. Give the anchor its own letter
$e=[l,h]$ and use $J=0$. Its fee vanishes since $h\le1.8<s_0$.

Start with the single row $v_a=G_{ea}$ for ordinary $a$ and $v_e=0$.
Advance by~\eqref{eq:step} without a shift or a prefix restriction, choosing
only ordinary letters but always updating and comparing the $e$-coordinate.
The invariant now applies up to the return to the anchor at time $T$;
initially the bound for this return just says $T\ge\sum_i q_i$. Thus after
$k-1$ advances some retained row must have $v_e\le T\le360+P(k-18)$.

\subsection{Recovering constraints across the cut}

A pair close together across the cut appears far apart in the linear order.
To recover part of the lost information, choose a set of active ordinary
letters and nonnegative half-widths satisfying
\begin{equation}\label{eq:widths}
 u_a+u_b\le g(r,s)\qquad(r\in a,\ s\in b;\ a,b\text{ active}),
\end{equation}
including $a=b$. Lift the angles to
$0=\alpha_0\le\alpha_1\le\cdots\le\alpha_{k-1}\le\alpha_k=360$, with
the anchor at both ends. Write $u_i=u_{a_i}$ for each point whose assigned
letter is active.

The arcs $[\alpha_i-u_i,\alpha_i+u_i]$ have disjoint interiors on the
circle. We seek a common boundary $z$ so that all their lifts fit in
$[z,360+z]$. This moves the boundary for the arcs, not the anchor.
\begin{center}\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,text=ink,font=\small,>=stealth]
\draw (-.5,0)--(5,0) (5.6,0)--(12,0);
\node at (5.3,0){$\cdots$};
\foreach \x/\lab in {0/0,10/360}{
 \fill[ink] (\x,0) circle(1.4pt) node[below right=3pt]{$\lab$};
 \draw[sea,dashed] (\x+1,-.3)--(\x+1,.6);
 \draw[->] (\x,.42)--node[above]{$z$}(\x+1,.42);
}
\foreach \x/\i in {2.5/i,9.5/j}{
 \filldraw[fill=sand!22,draw=sand] (\x-1.5,-.12) rectangle (\x+1.5,.12);
 \fill[ink] (\x,0) circle(1.4pt) node[below=4pt]{$\alpha_\i$};
 \draw[<->] (\x,.42)--node[above]{$u_\i$}(\x-1.5,.42);
}
\end{tikzpicture}\end{center}
\begin{lemma}\label{lem:offset}
After possibly reflecting the packing there is a common $z$ between zero
and the largest active half-width (zero for an empty set) such that every active point satisfies
\[
 \alpha_i\ge u_i+z,\qquad 360-\alpha_i\ge u_i-z.
\]
\end{lemma}
\begin{proof}
For any active $i,j$ we have $\alpha_i+360-\alpha_j\ge u_i+u_j$ by the
angular separation, or by $2u_i\le360$ if $i=j$. Hence
\[
 \max_j\{u_j-(360-\alpha_j)\}\le\min_i\{\alpha_i-u_i\}.
\]
Choose the point of this interval nearest zero. Its absolute value is at
most the largest width. If it is negative, reverse the list between the two
anchor marks and replace each interior angle by $360-\alpha_i$, changing
the sign of the offset. In particular a point at angle zero now has lifted
angle 360. If there are no active points take $z=0$.
\end{proof}

For an offset interval $[v,w]$ containing $z$, strengthen just the directed
edges incident to the anchor, for each active letter $a$:
\begin{equation}\label{eq:seam}
 G_{ea}\gets\max\{G_{ea},u_a+v+p_a/2\},\qquad
 G_{ae}\gets\max\{G_{ae},u_a-w+p_a/2\}.
\end{equation}
The first bound holds from the initial anchor to each active mark, the
second from that mark to the terminal anchor. Each includes half the mark's
fee. Intervening fees are still counted by~\eqref{eq:step}.

\subsection{The final comparisons}

Starting at $1.152$, take 19 successive anchor bands of width $0.024$ to
$1.608$, then ten of width $0.020$, truncating the last at $1.8$. The
exception in Table~\ref{tab:anchor} replaces just one of the first 19 bands.
The offset intervals are the consecutive pairs of listed cut values.

\begin{table}[ht]
\centering\small
\caption{Anchor searches. $A,n$ specify the ordinary grid in
Appendix~\ref{app:grids}.}\label{tab:anchor}
\begin{tabular}{lrrrl}
\toprule
Anchor bands & $P$ & $A$ & $n$ & Offset cuts\\
\midrule
First 19 except $[1.368,1.392]$ & 18.4 & 21 & 23 & $0,5.5,10.5$\\
$[1.368,1.392]$ & 17.6 & 24 & 27 & $0,5.5,10.5$\\
Last 10 & 19.3 & 24 & 26 & $0,4,8,12,17,24,34$\\
\bottomrule
\end{tabular}
\end{table}

For each of the $19\cdot2+10\cdot6=98$ choices of band and offset interval,
the checks give, for every retained row,
\[
 v_e>360+P\quad\text{after 18 advances},\qquad
 v_e>360+2P\quad\text{after 19 advances}.
\]
The smallest excess in the C++ computation is $0.074$ degrees: the bound is
$379.374$ against $379.3$ after 18 advances, with band $[1.728,1.748]$ and
offset interval $[8,12]$. The two strict tests exclude $k=19,20$, respectively.
This contradicts~\eqref{eq:remaining}, proving Theorem~\ref{thm:shell} and
hence Theorem~\ref{thm:main}.\hfill$\square$

\section{Verification}\label{sec:check}

The verification archive \archive{} contains the Lean project and a separate
C++17 implementation. Both generate the radial grids and angular tables from
integers. The C++ program prints the prefix lengths and the least excess
for each anchor band. The Lean proof uses only emptiness at the specified
lengths and strict terminal comparisons, not the reported margins or any
C++ output.

In Lean and Mathlib 4.36.0 the two results are in the namespace
\texttt{Packing37}. The first, \texttt{closed\_unit\_disks37\_iff}, uses
closed-ball containment and disjoint open balls. The second,
\texttt{packing37\_outer\_card}, gives the shell count. The kernel checks
the construction and the reduction to \texttt{Fixed.ChecksValid}, including
the rounding bounds, case coverage and pruning. The final theorems also
depend on nine closed computations by \texttt{decide +native}: four periodic
searches, three batches of anchor searches, and two annulus comparisons.
These computations rely on the correctness of compiled execution.
The file \texttt{Check.lean} prints the statements and axiom dependencies.

\paragraph{Provenance.} Jinhui Wang selected the 37-disk problem
and requested a proof or counterexample, formalization and publication drafts.
Wang also suggested the interactive perpendicular-bisector demonstration.
GPT-6.3 Astra developed the global lower bound, implemented the C++ checker
and wrote the manuscript and illustrated companion. GPT-6.2 Sol explored
alternative approaches, reviewed prior work, checked the geometric reduction
and search, and completed the Lean 4 formalization. A separate GPT-6.2 Sol
session reimplemented the finite checks from the English draft and reproduced
the numerical results. These were AI checks, not human peer review.
Both models ran through Claude Code. The text is primarily AI-generated.

\paragraph{Further reading.} An illustrated
\href{https://github.com/wjinhui/packing37/releases/download/v1.2/companion.pdf}{companion}
and a bilingual \href{https://github.com/wjinhui/packing37/releases/tag/v1.2}{interactive guide}
explain the search. The article and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} (wjinhui).

\newpage
\appendix
\section{Reproducing the finite checks}\label{app:data}

Here are all subdivision and rounding rules. In this appendix, store radii in
units of $10^{-6}$ and angles in units of $10^{-3}$ degrees. Convert the data
in the text and tables to these units before doing integer arithmetic. All
intervals include both endpoints. Use exact integers; the C++ checker uses
signed 128-bit intermediates for the cosine and distance tests, where
64 bits would not suffice.

\subsection{Angular lower bounds}
Put $M=10^6$, $S=10^{15}$ and $\Pi=3141592653589794> S\pi$.
For an integer $0\le d\le180000$ set
\[
 X=\left\lceil\frac{d\Pi}{180000\cdot4096}\right\rceil,\qquad
 Y_0=S-\left\lceil\frac{X^2}{2S}\right\rceil,\qquad
 Y_{i+1}=\begin{cases}
 \lfloor 2Y_i^2/S\rfloor-S & (Y_i\ge0),\\
 -S & (Y_i<0).
 \end{cases}
\]
Then $D_d=Y_{12}$ satisfies $D_d/S\le\cos(d\pi/180000)$.
Indeed, start with $\cos x\ge1-x^2/2$ and double the angle twelve times.
Before each doubling the angle is at most $\pi/2$, so a nonnegative lower
bound may be squared. The bound on $\pi$ follows, for example, from Machin's
formula by taking 13 and 4 terms, respectively, of the alternating series for
$\arctan(1/5)$ and $\arctan(1/239)$ in $16\arctan(1/5)-4\arctan(1/239)$.
To check $B<b$, use $2b^2(1+D_{160000}/S)>1$ with $b$ in real units;
$1+\cos160^\circ=2\sin^2 10^\circ$.

For positive integer radii $x,y$, return $360000$ if $x+y<M$ and $0$ if
$|x-y|\ge M$. Otherwise start with $(l,h)=(0,180001)$ and, while $h-l>1$,
test $d=\lfloor(l+h)/2\rfloor$:
\begin{equation}\label{eq:test}
 (x^2+y^2-M^2)S\le 2xyD_d.
\end{equation}
Replace $l$ by $d$ on success and $h$ by $d$ otherwise. Return $l$ and call the
result $H(x,y)$. Every successful test certifies that at this angle the
squared distance is at most one in real units. Thus the returned value is a
lower bound; no monotonicity of the rounded table is needed. For two bands,
$H(I,J)$ denotes the minimum over their four endpoint pairs. For example,
$H(I,I)=21335$ for $I=[1969620,2532100]$ and $H(I,I)=51446$ for
$I=[850000,1152000]$. Only 20000 and 51429, respectively, are required.

\newpage
\subsection{Fees and edges}
Write $s=1969620$, $c_*=2532100$, $b_*=2879390$. Subdivision of $[l,h]$
into $n$ parts uses endpoints $l+\lfloor(h-l)i/n\rfloor$, $0\le i\le n$.
For the table calculation only, subdivide each letter whose right endpoint
exceeds $s$ into 32 pieces; otherwise use one piece. For a piece $I=[l,h]$
use the fee
\[
 F(I)=J\,\mathbf 1_{h\le300000}+
 \mathbf 1_{l\ge s}\left\lfloor
 \frac{P\min\{10000,\max\{0,H(b_*,l)-10000\}\}}{10000}\right\rfloor .
\]
Here $P,J$ are in millidegrees. Take the minimum of $F(I)$ over pieces of
letter $a$ for $p_a$, and use
\[
 G_{ab}=\min_{I\subset a,\,I'\subset b}
 \left(H(I,I')+\left\lfloor\frac{F(I)+F(I')}{2}\right\rfloor\right),
\]
where only the indicated pieces enter the minimum. This keeps the angular
bound and the fees local to the same pair of pieces. Monotonicity of $f$ and
the corner test prove~\eqref{eq:edges}.

\subsection{Radial grids}\label{app:grids}
For readability, the endpoints in the following grid recipes are again in
real units; the counts are integers. An entry $[l,h]:n$ means the subdivision
above. The common final block $U_n$ has endpoints in integer units
\[
 s+\left\lfloor\frac{(c_*-s)i(4i+n)}{5n^2}\right\rfloor,
 \qquad 0\le i\le n.
\]
For the weighted upper-annulus check use $[1.8,s_0]:5$ followed by $U_{28}$.
For the four rows of Table~\ref{tab:prefix}, the initial blocks are respectively
\[
\begin{array}{ll}
 [0.30,0.50]:6, & [0.50,0.95]:13,\\
 {}[0.20,0.30]:4, & [0.70,0.95]:6,\\
 {}[0.15,0.20]:4, & [0.80,0.95]:6,\\
 {}[0.85,0.95]:5. &
\end{array}
\]
Append the four blocks with successive endpoints
$0.95,1.08,1.462,1.78,s_0$ and then $U_n$. The four counts and $n$ are
$(6,9,6,4;19)$ for rows 1--3 and $(9,13,9,6;31)$ for row 4.

For an anchor band with left endpoint $l$ and parameters $A,n$ from
Table~\ref{tab:anchor}, take the following ordinary letters, followed by
$U_n$:
\[
\begin{array}{ll}
 [0.85,0.95]:\lceil3A/20\rceil, & [0.95,1.08]:\lfloor A/3\rfloor,\\
 {}[1.08,1.152]:\lfloor A/6\rfloor, & [l,1.8]:\lceil1.4(1.8-l)A\rceil,\\
 {}[1.8,s_0]:\lfloor A/4\rfloor. &
\end{array}
\]
Append the anchor band as a separate terminal letter. All decimal constants
are exact rationals.

\subsection{Widths at the cut}
In the first two rows of Table~\ref{tab:anchor}, activate the letters of
$U_n$ and start each width at $10500$. In the last row activate the first
three blocks, those covering $[0.85,1.152]$. For right endpoint $h$ in
integer units, start the width at
\[
 \min\{34000,\ 62600-\lfloor33h/1000\rfloor,\ 74000-\lfloor45h/1000\rfloor\}.
\]
In grid order, decrease the initial width for each active letter $a$ to its
minimum with $\lfloor H(a,a)/2\rfloor$ and with $H(a,b)-u_b$ for every
earlier active $b$. Check that each result is nonnegative and at most the
last cut value. This gives~\eqref{eq:widths}. Use $\lfloor p_a/2\rfloor$
for both half-fees in~\eqref{eq:seam}. No seam adjustment is made for
inactive letters.

\newpage
\subsection{Search drivers}
In the pseudocode below, $G[j]$ is a row, a scalar added to a row acts on
all its entries, and maxima of rows are coordinatewise. The operation
\texttt{minimal} keeps one copy of each coordinatewise minimal row; any
additional rows may also be kept. The sorted cutoff below
can be used inside the loop over $j$.
\begin{small}
\begin{verbatim}
advance(F, L):
    out = empty list
    for each ordinary letter j:
        rows = { v in F : L == 0 or v[j] <= 0 }
        X = { max(v + p[j], v[j] + G[j]) - L : v in rows }
        append minimal(X) to out
    return out

for each periodic row with length d:       # all letters ordinary
    F = { G[j] - L : j ordinary }
    repeat d-1 times: F = advance(F, L)
    assert F is empty

for each anchor band and offset interval:
    G = base table with the two directed seam updates
    v = copy of G[e]; v[e] = 0
    F = { v }
    repeat 18 times: F = advance(F, 0)
    assert v[e] > 360000 + P   for every v in F
    F = advance(F, 0)
    assert v[e] > 360000 + 2*P for every v in F
\end{verbatim}
\end{small}

\paragraph{Optional acceleration for both searches.} Fix the next
letter $j$ and scan eligible rows in increasing order of their $j$-coordinate.
Once a successor $x$ has been produced, stop when the next input $v$ satisfies
\[
 v_j\ge\max_a\{x_a+L-G_{ja}\}.
\]
The second term of~\eqref{eq:step} alone makes every later successor at least
$x$, even after subtracting $L$. This remains safe if $x$ is itself replaced
by a smaller row. For unshifted rows set $L=0$.

\end{document}